\documentclass[11pt,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\newcommand{\PP}{\mathbb{P}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\title{Inverse spectra, slalom knots and optimal sensing on pendulum trees}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
At the rotation of largest Gram determinant of a unit planted pendulum tree, normalized to energy $n/2$, the squared frequencies give the Conway polynomial of its slalom knot. With the tensions held fixed, unit drift followed by unit kick represents the integral homological monodromy up to conjugacy and inversion. A single sequence of forks gives every expanding factor below the plastic constant, starting at Lehmer's number. For positive weights, any cyclic response at the first mass has $(n-1)!$ realizations up to scale and relabelling. We count the alternatives for arbitrary additional sensors at generic weights and find a smallest identifying set. For all weights we reconstruct from boundary moments and classify the possible locations of an unobserved pivot. On a uniform unlabelled unit tree the minimum identifying fraction of sensors concentrates exponentially about a positive constant, even with the full spectrum. We give convergent bounds for this constant and an algorithm to attain it asymptotically to any fixed accuracy.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth} X r@{}}
\toprule
Setting & Conclusion & Section \\
\midrule
Arbitrary weights & The rotating solution and the inverse spectrum & \ref{t:centre}\\
Unit weights & Conway polynomial and integral monodromy & \ref{t:knot}\\
Bounded steps & Paths and the two exceptional forks & \ref{t:growth}\\
Unstable steps & All factors below the plastic constant & \ref{t:growth}\\
Boundary response & Reconstruction and exponential spectral ambiguity & \ref{t:inverse}\\
Cyclic response & Counting all solutions and choosing sensors & \ref{t:cyclic}\\
Terminal sensors & All possible pivot locations & \ref{t:stem}\\
Random trees & Minimum sensor density and finite bounds & \ref{t:density}\\
\bottomrule
\end{tabularx}
\end{center}

\section{The rotating solution}\label{t:centre}
A rooted tree has a fixed root $0$ and $n$ further vertices of masses $m_v>0$. Direct the edges away from the root. Write $D$ for the edge by vertex incidence matrix with $+1$ at the child, $-1$ at the parent and the root column deleted. In parent order it is unit triangular. Let $L=\diag(l_v)$ contain the positive lengths indexed by children, and $M=\diag(m_v)$. The pivot is fixed and there is no field. At energy $E>0$ put
\[
 \theta=2E/n,\qquad B=\sqrt\theta\,L^{-1}D M^{-1/2}.
\]
For a single Cartesian component $x$ of all positions, use $q=\sqrt\theta\,L^{-1}Dx$ and $p=M^{1/2}\dot x$.

\begin{theorem}\label{t:motion}
In ambient dimension at least $2n$, the Gram matrix of the $n$ rod directions and $n$ vertex velocities of largest determinant describes a rigid rotation. Each Cartesian component satisfies
\[
 \dot q=Bp,\qquad \dot p=-B^Tq.
\]
The frequencies are the singular values of $B$. Conversely, for any given rooted tree, any $E>0$ and any $n$ distinct positive numbers, positive masses and lengths realize that list.
\end{theorem}
\begin{proof}
Use all Cartesian components as columns of two matrices $Q,P$ with rows indexed by the rods and the masses respectively. Their stacked row Gram determinant differs by a fixed factor from the given one. The first $n$ squared row norms equal $\theta$, and the last $n$ sum to $2E$. Hadamard and arithmetic-geometric mean give the unique maximizing Gram matrix $\theta I_{2n}$. It is attainable and satisfies the tangent constraints since all the rows are orthogonal. The displayed skew system preserves this Gram matrix. Its lower equation is Newton's law
\[
 M\ddot x=-D^T\theta L^{-2}Dx ,
\]
so the motion respects the rods with tension $\theta/l_v$. Uniqueness holds since the tree constraints are independent, successively at leaves. A singular value decomposition gives the frequencies and orthogonal rotation planes. A variation into any unused dimension satisfies the same linear system, since the first variations of the scalar products determining the tensions then vanish. Indeed the equations for tensions follow by twice differentiating the edge norms, with invertible Gram matrix of the constraint gradients.

For the converse set $m_v=\epsilon^{2\,\mathrm{depth}(v)}$ and $l_v=\sqrt\theta/(b_v\sqrt{m_v})$. Now $B$ has diagonal $b_v$ and parent entries $-\epsilon b_v$. At zero the labeled simple singular values have identity Jacobian in $b$, since they are the positive diagonal entries. The implicit function theorem at the desired list gives positive $b_v$ for all small positive $\epsilon$.
\end{proof}

\begin{corollary}\label{t:torus}
Every rooted tree admits a periodic maximizing rotation and also one whose orbit closure is an $n$-torus.
\end{corollary}
\begin{proof}
Prescribe distinct integers or rationally independent frequencies, respectively. All the planes occur since the stacked matrix has full row rank. The second assertion follows from the density theorem for linear motion on a torus.
\end{proof}

For comparison, at any configuration write $r_i=x_i-x_{\mathrm{parent}(i)}$ for an edge vector, $\pi_i=m_i\dot x_i$ for the vertex momentum and $s_i$ for tension divided by length. Before choosing the centre, Newton's equations are
\[
 \dot r_i=\pi_i/m_i-\dot x_{\mathrm{parent}(i)},\qquad
 \dot\pi_i=\sum_{j:\,\mathrm{parent}(j)=i}s_jr_j-s_ir_i.
\]
The pivot velocity is zero. A uniform field adds $-m_i g e$ to the second equation. On a chain the resulting list $r_1,\pi_1,\dots,r_n,\pi_n$ has only nearest-neighbour terms besides the field. At the free centre the $s_i$ become $\theta/l_i^2$, which explains the subdivision used below.

\section{Drift, kick and the slalom knot}\label{t:knot}
Use the two shears in the indicated order, with the centre tensions held fixed,
\[
 q^+=q+hBp,\qquad p^+=p-hB^Tq^+,\qquad
 U_h=\begin{pmatrix}I&hB\\-hB^T&I-h^2B^TB\end{pmatrix}.
\]
These are the two Hamiltonian steps of the quadratic system with constant Poisson matrix $\left(\begin{smallmatrix}0&B\\-B^T&0\end{smallmatrix}\right)$. We study this discretization. The continuous system is orthogonal for all choices of $B$, and the full constrained time step would also have to determine its multipliers.

For the knot and growth results take $m_v=l_v=1$ and $E=n/2$. A planted tree has just one edge at its root. Give it any planar embedding. Subdivide every edge once and remove the root and its remaining half-edge, giving a tree $\mathcal T$ on $2n$ vertices. This is the Dynkin diagram of A'Campo's slalom divide \cite[Sections 1, 3, 4]{ACa}. Denote the slalom knot by $K$. Multiple edges at the root of the original rooted tree simply give independent planted trees after splitting the root.

\begin{maintheorem}\label{t:ident}
Up to an integral change of basis and the convention of inverses for monodromy, $U_1$ acts on first homology as the monodromy of $K$. With $\nabla_K(0)=1$,
\[
 \nabla_K(z)=\det(z^2I+B^TB)=\prod_{j=1}^n(z^2+\omega_j^2)
 =\sum_{s=0}^n m_s(\mathcal T) z^{2n-2s},
\]
where $m_s$ counts matchings of size $s$ and $\omega_j$ are the continuous frequencies. Moreover
\[
 \det(tI-U_h)=\det\big((t-1)^2I+t h^2 B^TB\big).
\]
\end{maintheorem}
\begin{proof}
Colour the inserted vertices first and the old nonroot vertices second. The incidence between these classes is $|B|$ entrywise. Row and column sign changes turn $B$ into $|B|$ since signs can be propagated from any vertex of a tree without conflict. In the core basis of A'Campo's plumbed fibre, the intersection form is
$\left(\begin{smallmatrix}0&|B|\\-|B|^T&0\end{smallmatrix}\right)$ up to sign. The core curves are an integral basis since each new annulus plumbed along a disc adds one free generator. A positive Dehn twist adds to a cycle its signed intersection with the core times that core. Thus the products within the two colours act by precisely the two shears. Reversing the order of the products conjugates their product, and reversing both twist conventions gives the inverse up to this conjugacy. We use here A'Campo's identification of the slalom monodromy with that product.

Orthogonal singular coordinates split $U_h$ into blocks of determinant one and trace $2-h^2\omega_j^2$, proving the characteristic formula. For a fibred knot the infinite cyclic cover retracts onto its fibre with deck action given by monodromy. Hence the Alexander module has presentation $tI-U_1$ up to inversion and basis change. The symmetric normalization is $t^{-n}\det(tI-U_1)$, since it is reciprocal and evaluates at one to $\det(B)^2=1$. Substitute $z=t^{1/2}-t^{-1/2}$ for the Conway normalization. Finally expand
\[
 \det\begin{pmatrix}zI&B\\-B^T&zI\end{pmatrix}.
\]
The tree permits only fixed points and transpositions in any nonzero permutation term. Each transposition contributes one with its sign included. This proves the matching formula.
\end{proof}

For arbitrary weights the expansion uses the product of the squared edge entries in each matching. Deletion of any leaf $v$ with neighbour $u$ gives the recurrence $P_T=zP_{T-v}+B_{vu}^2P_{T-\{v,u\}}$, interpreting the edge weight in the appropriate orientation. Polynomials multiply on disjoint unions. In particular one obtains the spectra with integer arithmetic in the unit case. The knot type need not be determined by this calculation.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.98]
\begin{scope}[shift={(0,0)}]
\draw[very thick,Ink] (0,0)--(1.2,0)--(2.4,0)--(3.6,0)--(4.8,0) (1.2,0)--(1.2,1.2);
\foreach \x in {1.2,2.4,3.6,4.8} \fill[Blue](\x,0) circle(3.8pt);
\fill[Blue](1.2,1.2) circle(3.8pt);
\fill[Rust](-.12,-.12) rectangle(.12,.12);
\node[below] at (0,-.22){$0$};
\node at (2.4,-1.15){Five rods and the pivot};
\end{scope}
\begin{scope}[shift={(6.5,0)}]
\draw[very thick,Ink] (0,0)--(7,0) (1,0)--(1,2);
\foreach \x in {1,3,5,7} \fill[Blue](\x,0) circle(3.8pt);
\foreach \x in {0,2,4,6} \fill[Teal] (\x,0) circle(3.8pt);
\fill[Blue](1,2) circle(3.8pt);
\fill[Teal](1,1) circle(3.8pt);
\node[below] at (.5,-.14){$1$};
\node[left] at (.87,1){$2$};
\node[below] at (4,-.14){$6$};
\node at (3.5,-1.15){The ten vertices of $E_{10}$};
\end{scope}
\end{tikzpicture}
\caption{The first unstable planted tree. Each teal vertex is a rod and each blue vertex carries mass. Deleting the pivot leaves arms of lengths $1,2,6$ in the incidence tree. The two colours give the two shears of the monodromy.}
\label{t:pic}
\end{figure}

\section{The first accumulation point}\label{t:growth}
Let $\rho$ denote spectral radius and let $p>1$ be the real root of $p^3=p+1$. Put $R=\rho(U_1)$. The following gives the entire range through $p$ in the planted class. The Coxeter bounds and the role of Lehmer's number in the broader class are due to prior work, in particular McMullen \cite{Mc}. We give a direct proof using the parity of the arms.

\begin{maintheorem}\label{t:class}
The bounded planted trees are the paths and two forks. All have finite order.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Incidence tree & Rods & Knot & Order of $U_1$\\
\midrule
$A_{2n}$ & $n$ & $T(2,2n+1)$ & $4n+2$\\
$E_6$ with arms $1,2,2$ & $3$ & $T(3,4)$ & $12$\\
$E_8$ with arms $1,2,4$ & $4$ & $T(3,5)$ & $15$\\
\bottomrule
\end{tabular}
\end{center}
The values $1<R<p$ occur only for arms $1,2,2j$ with $j\ge3$. They increase strictly to $p$ and begin at Lehmer's number, the largest real root of
\[
 t^{10}+t^9-t^7-t^6-t^5-t^4-t^3+t+1 .
\]
Every other planted tree has $R>p$. For general rooted trees take the largest growth factor of the planted parts and, in the bounded case, the least common multiple of the orders.
\end{maintheorem}
\begin{proof}
For $h>0$ a singular block is bounded in powers for $h\omega<2$, has a nontrivial Jordan block at $2$, and grows exponentially for $h\omega>2$. The largest singular value is the adjacency radius $x$ of $\mathcal T$, by bipartition. For $x>2$ the growth factor satisfies
\[
 x=\sqrt R+1/\sqrt R .
\]
For paths the tridiagonal difference equation gives singular values $2\sin((2i-1)\pi/(4n+2))$, $1\le i\le n$, by taking eigenvectors $\sin(jl\pi/(2n+1))$ of adjacency. The first angle in the step is $\pi/(2n+1)$, giving the asserted order.

For a star with arm lengths $a_i$ measured in edges define $f_0=0$, $f_{l+1}(x)=1/(x-f_l(x))$ at $x\ge2$. Solving the eigenvector equation from each leaf to the centre gives $x=\sum_i f_{a_i}(x)$. The right side decreases, and $f_l(2)=l/(l+1)$. Thus comparison at $2$ decides whether the radius exceeds $2$, since a solution at or above $2$ has a positive eigenvector. With $x_*= \sqrt p+1/\sqrt p$,
\[
 f_l(x_*)=\frac{1-p^{-l}}{\sqrt p(1-p^{-l-1})},\qquad
 f_1(x_*)+f_2(x_*)+1/\sqrt p=x_* ,
\]
the last equality by $p^3=p+1$. So the arms $1,2,2j$ give radius below two for $j=1,2$ and between $2$ and $x_*$ thereafter. The limit is $x_*$ since for each $2<x<x_*$ the increasing limits of the arm ratios give a sum larger than $x$.

A vertex of degree at least four contains the arms $1,2,2,2$. With two or more branching vertices choose a downstream one with a branching ancestor, obtaining $3,2,2$ along the route to the root and two descendant paths. With just one trivalent vertex the arm towards the root is odd and the other two even. Outside the sequence already treated this contains $3,2,2$ or $1,4,4$. Each of these three lower bounds exceeds $x_*$: substitute $101/50>x_*$ into the recurrence to obtain $\sum f_{a_i}(101/50)>101/50$ in each case. The rational upper bound follows from $1.324<p<1.325$. Adjacency radius increases strictly under proper connected extension by the positive eigenvector theorem.

Finally the leaf recurrence and $t^n\nabla_K(\sqrt t-1/\sqrt t)$ give for the first three forks
\[
 \Phi_{12}(t)\Phi_6(t),\quad \Phi_{15}(t),\quad
 t^{10}-t^9+t^7-t^6+t^5-t^4+t^3-t+1,
\]
where $\Phi_l$ is the cyclotomic polynomial. Equivalently substitute the path polynomials $P_0=1$, $P_1=z$, $P_i=zP_{i-1}+P_{i-2}$ into $z\prod P_{a_i}+\sum_i P_{a_i-1}\prod_{j\ne i}P_{a_j}$. This proves the orders and the minimum. The knot identifications are A'Campo's Theorem 1 \cite{ACa}.
\end{proof}

For the growing forks the unit step has just one expanding direction, since deletion of the branch vertex leaves paths of radius below two, and eigenvalues interlace. Its toral automorphism therefore has entropy $\log R$ by the entropy formula for integral toral automorphisms \cite{Bo}. In particular the first accumulation of these positive entropies is $\log p$. None of the growth assertions concerns the entropy of the nonlinear rod motion.

\section{What measurements determine the tree?}\label{t:inverse}
A frequency list may fail to identify even a unit tree. Write a planted tree by the successive parent labels of vertices $1,\dots,n$, with pivot $0$. The trees
\[
 (0,1,1,3,4,3,6,7,7),\qquad (0,1,2,1,4,5,5,7,7)
\]
have branch sizes $1,7$ and $2,6$ below the first moving vertex. Their matching counts agree:
\[
 (1,17,117,421,856,996,643,211,29,1).
\]
For verification start at each leaf and compute the pair $(A,F)$ of matching generating functions in a variable $x$, respectively unrestricted and with the top vertex unused. For child pairs $(A_i,F_i)$ use
\[
 F=\prod_i A_i,\qquad A=F+x\sum_i F_i\prod_{j\ne i} A_j .
\]
Apply also the one-child rule $(A,F)\mapsto(A+xF,A)$ for each inserted vertex. This gives the displayed coefficients by multiplication.

\begin{proposition}\label{t:many}
For every $j\ge1$ there are $2^j$ nonisomorphic planted trees with $17j+17$ rods sharing both the full frequency polynomial and every return moment at the first mass.
\end{proposition}
\begin{proof}
We use the limb substitution method of spectral graph theory \cite{McK}. The two lists
\[
\begin{aligned}
 &(0,1,2,3,3,1,6,7,8,6,10,11,12,13,12,15),\\
 &(0,1,2,3,2,5,1,7,8,9,10,8,12,13,14,14)
\end{aligned}
\]
have branch sizes $4,11$ and $5,10$. Applying the same two rules, including the inserted vertex adjacent to the pivot, gives the following common pair, in ascending coefficient order:
\[
\begin{aligned}
 A:\ &1,31,431,3553,19347,73384,199265,392030,559319,\\
     &573607,414864,205042,65976,12847,1356,66,1,\\
 F:\ &1,30,403,3204,16790,61134,158872,298044,403645,\\
     &390698,264678,121200,35493,6074,518,16 .
\end{aligned}
\]
Take a path of $j+17$ rods from the pivot and graft either list by its pivot at each of the first $j$ masses. The continuation has more than sixteen vertices at each choice, so the choices can be read from the rooted graph. The full matching polynomial and the polynomial after deleting the first mass vertex in the incidence tree are unchanged by every substitution, by the two rules. By the cofactor formula their ratio, with the powers of the spectral variable restored, is the diagonal resolvent at that mass of the skew matrix in Theorem~\ref{t:ident}. Its Laurent expansion at infinity gives all the return moments.
\end{proof}

\begin{maintheorem}\label{t:typical}
There are constants $\delta,c>0$ with the following property for all sufficiently large $n$ and a uniformly chosen unlabelled planted tree with $n$ rods. Except with probability at most $e^{-cn}$, \emph{every} set of at most $\delta n$ sensor masses, even with the first mass added, has at least $e^{cn}$ nonisomorphic alternatives. They have the same unit frequencies and the same entire matrix of responses between the marked masses in the linear motion at all times. The assertion persists after adding any common symmetric matrix supported on those masses to $A=B^TB$.
\end{maintheorem}
\begin{proof}
We refine the counting argument for limb equivalence of Law \cite[Theorem 4.3]{Law} by retaining arbitrary marked sites. Call the two rooted subtrees on sixteen masses above $U,V$, omitting the pivot. Occurrences as full descendant subtrees are disjoint. For $n>16$ they avoid the first mass. Replacing one by the other preserves every entry of the resolvent on the complement. Indeed in the skew matrix the inserted vertex at the attachment is inside the removed block. The block determinant and its cofactor there are the two matching polynomials computed above with the appropriate powers of the variable restored. The Schur complement therefore stays unchanged. On the masses the resolvent block of the skew matrix is $z(z^2I+A)^{-1}$. Expansion at infinity proves equality of all moments. For a perturbation on the marked set the same conclusions follow by Schur complementation in $zI-A$, including equality of characteristic polynomials by the determinant identity. The responses follow by the series for the solution of $p''=-Ap$.

We include the growth comparison. Write $T(x)$ for the ordinary generating function of unlabelled rooted trees by number of vertices, and $U_0(x)$ for those avoiding $V$. The root has a multiset of children, so
\[
 T=x\exp\left(\sum_{j\ge1}T(x^j)/j\right),\qquad
 U_0=x\exp\left(\sum_{j\ge1}U_0(x^j)/j\right)-x^{16}.
\]
Indeed expanding the product of $(1-x^l)^{-1}$ over allowed children of size $l$ gives the exponential. Only $V$ itself is to be removed at the root. Put $t_n=[x^n]T$. Its exponential growth rate exists: $t_{a+b+1}\ge t_at_b/2$ by joining two children to a new root. Apply superadditivity to $\log(t_{m-1}/2)$ for $m\ge2$, writing large indices as multiples of a fixed $m$ plus a remainder in $[2,m+1]$. Since $t_4=4$ and plane trees give the upper bound $4^n$ by contour words, the radius $\rho$ satisfies $0<\rho<1$.

The terms $j\ge2$ are analytic near $\rho$ by uniform convergence. Differentiating gives $T(x)<1$ for $0<x<\rho$ because $T'>0$ and $(1-T)T'>0$. Thus $T(\rho)\le1$. Now
\[
 U_0(\rho)+\rho^{16}
 =\rho\exp\left(\sum_{j\ge1}U_0(\rho^j)/j\right)< T(\rho)
\]
by strict inequality of the series. The implicit derivative in $U_0$ of the equation with all terms on one side is nonzero. Hence $U_0$ is analytic near $\rho$ and its radius is larger. Indeed its nonnegative derivatives at $\rho$ are limits from below, so summing the Taylor series at $\rho$ a little to the right and interchanging nonnegative sums gives the original series there. Consequently $[x^n]U_0\le e^{-\gamma n}t_n$ for some $\gamma>0$ and large $n$.

Turn every $V$ into $U$ and choose a representative of the resulting tree. Its occurrences of $U$ are the possible sites. For each original isomorphism class choose one binary string on these sites that produces it. This removes any issue with symmetries. A set of $s$ sensors meets at most $s$ sites. Freezing the bits at those sites preserves the marked response, since we can identify the entire common exterior and the frozen sites. For a fixed representative there are at most
\[
 \sum_{j\le\delta n}\binom nj2^j\le (1+2u)^n u^{-\delta n}
\]
possible restrictions for $0<u<1$. Choose $u$ and then $\delta$ small enough that this is at most $e^{\gamma n/3}$. Each restriction admitting fewer than $2e^{cn}$ strings accounts for at most that many exceptional trees. Summing over restrictions and representatives proves the assertion for all large $n$ with, for example, $c=\gamma/5$.
\end{proof}

For positive weights let $A=B^TB$ on the masses, so $p''=-Ap$. In the linear motion, responses to unit initial values of $p$ at specified masses with $q=0$ give the matrices $(-1)^l(A^l)_{SS}$ by taking derivatives of order $2l$ there. Such data also describe the normal equation in one extra dimension. The following finite calculation is related to inverse boundary spectral problems for graphs \cite{BILL}.

\begin{maintheorem}\label{t:recover}
For a planted tree take as sensors $S$ the first moving vertex and all terminal vertices. The matrices $(A^l)_{SS}$, $0\le l\le2n-1$, determine the tree with these markings. If $E$ is known they determine all masses and squared lengths up to
\[
 m_i\mapsto c m_i,\qquad l_i^2\mapsto l_i^2/c,\qquad c>0 .
\]
With the first mass set to one, reconstruction uses field operations and equality tests on the data and $\theta$. If the diameter of the moving tree is $b$ and the colouring procedure below takes $r$ rounds, orders through $\max(b,2r+1)$ suffice.
\end{maintheorem}
\begin{proof}
The first nonzero entry in the moment sequence for two distinct sensors occurs at their distance. The unique shortest walk has nonzero weight. This distance matrix determines the tree including all vertices of degree two. For each terminal path from the first vertex its common initial length with any other is half the sum of their lengths minus their mutual distance. Attach paths successively along their longest known prefix, subdividing into unit edges.

Colour the sensors. Each coloured vertex with just one uncoloured neighbour colours it in the next round. This exhausts the tree by working from the leaves towards the first vertex. Represent coloured vectors $w_i$ as positive multiples of the coordinate vectors, initially unit, in the span of $A^l e_s$ for $s\in S$ and $l$ at most the round number. If $j$ is the unique uncoloured neighbour of $i$, subtract the projections of $-Aw_i$ onto the already coloured axes. The result is a positive multiple of $e_j$ because off-diagonal edge entries are negative. Keep any one proposal for each new vertex. All scalar products needed are moments since $A$ is symmetric. At the end we know
\[
 H=W^TW,\qquad K=W^TAW,\qquad W=(w_i)_i ,
\]
using moments through $2r+1$. In particular $H$ is positive diagonal.

The vector of square roots of masses is mapped by $A$ to a positive multiple of $e_1$ since $D\mathbf1=e_1$. Solve $y\propto K^{-1}e_1$, $y_1=1$. Then $Wy$ is that vector in the chosen normalization. Hence $m_i=H_{ii}y_i^2$, and $\diag(y)K\diag(y)$ equals $D^T\theta L^{-2}D$. Read each internal edge weight from its negative off-diagonal entry and the pivot weight from the first row sum. These give the lengths and finish the proof.
\end{proof}

\section{Counting solutions and choosing sensors}\label{t:cyclic}
Keep $E$ and the number $n$ of moving vertices fixed. We count up to isomorphisms preserving the marks individually and up to the scale in Theorem~\ref{t:recover}. All edge entries of $A$ are negative. Conversely every positive definite symmetric matrix with this sign pattern on a tree has a unique physical interpretation up to scale for any specified first vertex $a$. Indeed $A^{-1}e_a>0$ by the geometric series in $I-A/c$ for $c>\|A\|$, so the row sum argument in Theorem~\ref{t:recover} applies.

Let $a$ be the first moving vertex. It is cyclic if $e_a,Ae_a,\ldots,A^{n-1}e_a$ span. Then
\[
 R(z)=e_a^T(zI-A)^{-1}e_a=\sum_{i=1}^n\frac{w_i}{z-\lambda_i},
 \qquad 0<\lambda_1<\cdots<\lambda_n,\quad w_i>0,\quad\sum w_i=1.
\]
Prescribing $R$ amounts to prescribing the spectrum and the strictly interlacing spectrum after deleting $a$, by the cofactor formula. The existence assertion for a given tree is the strict interlacing case of Leal Duarte's construction \cite{LD}. We give the recursion to keep track of all the solutions.

\begin{theorem}\label{t:factorial}
Every such $R$ occurs on every planted tree. On a fixed moving tree $T$ rooted at $a$ the number of solutions is
\[
 \frac{(n-1)!}{|\operatorname{Aut}(T,a)|\,\prod_{v\ne a}|T_v|},
\]
where $T_v$ is the descendant tree including $v$. Over all trees the number is $(n-1)!$.
\end{theorem}
\begin{proof}
The mean $\beta=\sum w_i\lambda_i$ is the first diagonal entry. At the $n-1$ simple zeros $\mu$ of $R$ put $r_\mu=-1/R'(\mu)>0$. By partial fractions and the Schur complement,
\[
 z-\beta-1/R(z)=\sum_\mu\frac{r_\mu}{z-\mu}
 =\sum_{j} b_j^2 R_j(z)
\]
where $-b_j$ couples $a$ to child $j$ and $R_j$ is the child's diagonal resolvent in its own principal block. All $n-1$ poles must occur, so these blocks have disjoint spectra and cyclic roots. Partition the poles among children according to their sizes. On a part take $b_j^2$ equal to its sum of residues and use the normalized residues for $R_j$. Recursion terminates at singletons. The assembled matrix has $n$ visible positive eigenvalues by the identity, and is thus positive definite.

For distinguishable vertices the multinomial choices multiply down the tree, giving $(n-1)!/\prod_{v\ne a}|T_v|$ by cancellation. No nonidentity symmetry fixes a realization since it would fix a cyclic vector and commute with $A$. This proves the first count. With topology free, sum over set partitions of the poles. By induction a part of size $b$ contributes $(b-1)!$, the number of cyclic orders on it. A partition with a cyclic order on each part is a permutation.
\end{proof}

\begin{maintheorem}\label{t:sensors}
Mark $a$ and any other vertices. Write $P$ for the union of their paths from $a$, including $a$. For $v\in P$ let $s_v$ be the total size of the child trees at $v$ disjoint from $P$. For generic positive weights, just the moments
\[
 (A^l)_{ua},\quad u\text{ marked},\qquad 0\le l\le 2n-1
\]
determine $P$ with its marks, all $s_v$ and precisely
$\prod_{v\in P}s_v!$ solutions. Every solution has the same full matrix of marked responses at every time.
\end{maintheorem}
\begin{proof}
We first justify genericity simultaneously for all competing trees. The ordered $\lambda_i,w_i$ vary in an open set of dimension $2n-1$ after removing one weight. Each fixed recursive assignment of ordered poles gives an analytic semialgebraic map to the $2n-1$ matrix entries on its tree, with analytic left inverse given by the spectral data. Its image is open. Failure of cyclicity at any vertex of any descendant block is a proper polynomial condition in matrix entries. Indeed the corresponding Krylov determinant can be made nonzero by Theorem~\ref{t:factorial} on the block rooted at that vertex, extending with small edge entries. Thus the bad sets pulled back by any assignment have smaller dimension. There are finitely many assignments over all trees. Their union still has smaller dimension and maps back to sets of smaller dimension on every fixed tree. Noncyclicity at $a$ itself is also exceptional. This proves the assertion for generic matrices and hence for physical data by the inverse parametrization. In particular a competing solution with a zero eigenvector coordinate in such a block is excluded by the data alone.

The root moments recover the monic characteristic polynomial by solving its recurrence against powers $0$ through $n-1$, since the Hankel matrix is the Gram matrix of a cyclic basis. Choose the signs of the unit eigenvectors so their $a$ coordinates are positive. The Vandermonde equations give the squares of those coordinates and their products with every marked coordinate. Hence in the diagonal spectral basis we know $A$, $e_a$ and every marked axis. This also proves equality of all marked responses.

Compress to $e_a^\perp$ and diagonalize. Each mark other than $a$ has nonzero coordinates on precisely the eigenvalues of its child block by the simultaneous assertion above. Thus the distinct supports give all parts containing marks, with their entire spectra. On each such part the normalized negative projection of $Ae_a$ is the child axis. This identifies any coincident mark and permits recursion. The remaining poles can be partitioned freely without affecting any marked coordinates, since they enter only through their fixed sum of fractions. At $v$ there are $s_v$ such poles, giving $s_v!$ possibilities by the permutation count. Different choices cannot be identified by an isomorphism, since the marked paths are fixed and the pole sets distinguish the parts.
\end{proof}

\begin{corollary}\label{t:minimum}
With the first mass marked, generic identification is equivalent to $s_v\le1$ throughout $P$. A minimum set of additional sensors can be chosen among terminal vertices. At each nonterminal vertex with $t$ terminal children choose $\max(0,t-1)$ of them, increasing this to one if the vertex differs from $a$ and its only child is terminal.
\end{corollary}
\begin{proof}
Every nonterminal vertex must be in $P$, as omitting one hides at least two vertices in one part of the complement. At most one terminal child may be omitted at each vertex. If a vertex has a sole child which is terminal, either that vertex or the child must be marked, unless the vertex is $a$. In this last case no additional mark is needed. These disjoint requirements suffice by induction from the ends.
\end{proof}
\section{Locating an unobserved pivot}\label{t:stem}
Now mark only the terminal masses, meaning the vertices with no children. Assume there are at least two. Let $P$ be their spanning subtree in the moving tree. Its leaves are precisely the marks. There is a path from the first moving vertex to a vertex $v$ of $P$, possibly of length zero. Call its vertices outside $P$ the stem and let $h=n-|P|$ be their number. Thus $v$ is internal in $P$. Use principal submatrices of $A$, retaining the original diagonal.

\begin{maintheorem}\label{t:locate}
Given $n,E$ and terminal moments through $2n-1$, one determines $P,h$ and all the possibilities for the planted tree and its masses and lengths, up to the scale in Theorem~\ref{t:recover}. Each possible attachment gives one solution.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item If $h=0$, every internal vertex of $P$ can be the first mass.
\item If $h>0$, start with any solution attached at $v$. Another internal vertex $w$ is possible if and only if
\[
 \operatorname{spec} A_{\rm stem}
 \ \subseteq\ \bigcap_{i=1}^s\operatorname{spec} A_{(v_{i-1},v_i)},
\]
where $v=v_0,\ldots,v_s=w$ records the endpoints and all intervening branch vertices of $P$, and $(a,b)$ is the open path between them. In particular the solution is unique for generic weights. Distinct possible sites are at distance at least $h+1$.
\end{enumerate}
For $P$ a path of $b\ge2$ edges and $h>0$, the largest number of possibilities is $1+\lfloor(b-2)/(h+1)\rfloor$.
\end{maintheorem}
\begin{proof}
Use distances as in Theorem~\ref{t:recover}, rooting the construction of $P$ at any one mark. For each internal vertex attach a path of $h$ new vertices. The terminal vertices colour the tree all the way to the first vertex, so the preceding algorithm applies, solving with the coordinate vector of that vertex $a$ and setting $y_a=1$. When $a$ is hidden, $w_a$ may have nonunit norm. Divide both the masses and the edge weights so obtained by $H_{aa}$ to give first mass one, which multiplies the squared lengths by $H_{aa}$. Discard any candidate failing a sign, orthogonality, positivity or moment test. This lists all solutions. With a single terminal instead, the tree is a path and the same calculation from one end suffices.

Two successful candidates are orthogonally conjugate by a map fixing the marks. Indeed the vectors $A^j e_s$, $j<n$, span by colouring, and their Gram matrix and the matrix of the form with $A$ inserted agree. Every choice of first vertex gives physical data by Section~\ref{t:cyclic}. This proves the assertion when $h=0$.

Compare attachments at $v,w$ for $h>0$. The conjugacy identifies the axes off the path in $P$ by colouring from the leaves of each side branch. It also identifies every $v_i$, since each has such a branch. At each step the sole remaining off-diagonal entry has known sign. Compress away the common vertices off the path. In the remaining matrix take the Schur complement of all open segments and the stem in $zI-A$, retaining the $v_i$. This matrix is the same for both choices, since the conjugacy fixes those axes. The entry between $v_{i-1}$ and $v_i$ is a nonzero constant divided by $\det(zI-A_{(v_{i-1},v_i)})$ by expansion along the path, including the empty path interior with determinant one. Thus each corresponding pair of open segments has the same spectrum. Each path block has simple spectrum and each endpoint sees every eigenvector, by the three-term recurrence. Fix a pole of the stem. At $v$ the first segment must contribute a strictly larger absolute diagonal residue in the second solution, to make up for the missing stem. Here we use the common sign of all diagonal residues. At a pole of a segment, its contribution to the two endpoint residues is a rank-one matrix with nonzero off-diagonal entry, since the eigenspace is simple. Hence the product of its two diagonal residues is fixed by the common off-diagonal entry. The absolute contribution of this segment at $v_1$ must therefore decrease. If $v_1\ne w$ the next segment must make up the difference. Iteration proves necessity, with an empty segment precluding the change.

For sufficiency first suppose $s=1$. Let $k$ be the size of the path interior, so $k\ge h$. On the direct sum of the two eliminated blocks write $J$ for their matrix and $a,b'$ for their coupling columns to $v,w$. The cyclic space of $a$ under $J$ has dimension $k$, since $a$ meets every eigenspace and there are $k$ distinct eigenvalues. Orthogonalize $a,Ja,\ldots,J^{k-1}a$ in this order. Symmetry gives a tridiagonal matrix with all neighbouring entries nonzero. The projection of $b'$ lies on the last axis and is nonzero, since
\[
 (b')^TJ^i a=0\quad (0\le i<k-1),\qquad (b')^TJ^{k-1}a\ne0
\]
by the unique shortest path. The orthogonal complement has one dimension for each common eigenvalue. On each such two-dimensional eigenspace $a$ has both components nonzero while $b'$ meets only the path component. Thus the remaining projection of $b'$ is cyclic on the complement. Orthogonalizing there produces a stem of length $h$ at $w$.

Choose signs successively to make the edges negative, starting from $v$ on the interior and from $w$ on the new stem. The closing edge to $w$ has the required sign as the product along the path is unchanged by the displayed moment. No side branch meets the open segment. The change acts only on eliminated vertices, preserves positive definiteness and leaves the spectrum of the new stem unchanged. Thus for arbitrary $s$ repeat the move across the successive segments. This proves the equivalence.

Disjoint spectra of disjoint path blocks hold off a proper algebraic subset, using their characteristic resultants. Indeed a diagonal with distinct positive entries and sufficiently small negative edge entries gives an example by the inverse construction above. The characteristic coefficients are rational in the physical data by diagonal similarity. Finally the distance bound gives the stated upper bound on a path. For equality use diagonal $4$, all edge entries $-1$, with the stem attached one edge from the left end. This matrix is positive definite by diagonal dominance. Each next move by $h+1$ edges meets an unchanged block identical to the initial stem. All the indicated sites are therefore possible.
\end{proof}

\begin{corollary}\label{t:matrix}
Let a real symmetric matrix have a tree as its off-diagonal graph, with all edge entries negative. Suppose the marked vertices are leaves and at most one leaf is unmarked. With at least two marks, the full marked moment sequence determines the size. For size at least three the alternatives for the matrix up to relabelling are precisely those of Theorem~\ref{t:locate}, with a single matrix when $h=0$.
\end{corollary}
\begin{proof}
Compute the ranks of the block Hankel matrices $((A^{i+j})_{SS})_{0\le i,j\le l}$. These are the dimensions of the successive Krylov spaces, which exhaust the vertices by colouring from all but one leaf. At the first equality of successive ranks the space is invariant, so its dimension is the size. For comparison one may shift both matrices by the same scalar multiple of the identity to make them positive definite. The moment data transform by the binomial theorem, and the spectral inclusions are unchanged. The inverse construction in the proof then applies. For size two the first moment is the entire matrix. With no stem, the different choices of first vertex only change the physical interpretation.
\end{proof}
\section{The minimum sensor density}\label{t:density}

Return to unit weights and $\theta=1$. For a planted tree $T$ let $a(T)$ be the smallest number of marks for which the spectrum and joint responses determine its unmarked rooted isomorphism type among planted trees. Marks in a competitor must give the same data in the given order. One can include the first mass at cost at most one. It is then recognizable since $(A^{-1})_{ii}$ is the distance to the pivot, by summing along the path in $D^{-1}$.

\begin{maintheorem}\label{t:densitylaw}
There is a constant $0<\alpha<1$ such that on a uniform unlabelled planted tree with $n$ rods, for every $\epsilon>0$ and all sufficiently large $n$,
\[
 \PP\bigl(|a(T)/n-\alpha|>\epsilon\bigr)\le e^{-c_\epsilon n},
 \qquad c_\epsilon>0 .
\]
Finite optimizations give upper and lower bounds for $\alpha$ with gap tending to zero. For each fixed $\epsilon>0$ an algorithm taking linear time in $n$ after finite preprocessing gives an identifying set, of size at most $a(T)+\epsilon n$ except with exponentially small probability.
\end{maintheorem}

\paragraph{Separating the observations.}
Take any connected set $S$ of marked vertices containing the first mass. The vertices of $S$ are designated in the data. Delete its internal edges. At every $v\in S$ this leaves a rooted tree $P_v$ with first mass $v$, using an artificial pivot. Additional marks belong to the piece of their unique closest vertex in $S$, since distances are read from moments. Write $A_P$ for the grounded unit matrix of a piece.

\begin{proposition}\label{t:split}
The observations are equivalent to the tree on $S$ with its root, the marked resolvent on each $P_v$ including its root, and the single product
$\prod_{v\in S}\det(zI-A_{P_v})$. Even the sizes of the pieces are determined by the resolvents alone once the separating tree is known.
\end{proposition}
\begin{proof}
The edges of $S$ are known from first moments, so they remain a connected subtree in every competitor. The difference between $A$ and the direct sum of the $A_{P_v}$ is supported on $S$. It is the Laplacian of the tree on $S$ minus one on the diagonal of every nonroot vertex there. For any perturbation $C$ supported on marked axes, writing $R$ for the marked resolvent before perturbation, the new one is $(I-RC)^{-1}R$ and the characteristic polynomial is multiplied by $\det(I-RC)$ by block elimination. This works in both directions. For a piece with first vertex $v$, $A_P^{-1}e_v=\mathbf1$, so $(A_P^{-2})_{vv}=|P|$. This quantity is minus the derivative of the diagonal resolvent at zero.
\end{proof}

In particular one can solve the inverse problem by independent finite lists and one product test, allowing all competitors of the indicated sizes. For a bound $B$ on piece size, one integer evaluation suffices for each local resolvent comparison. Use $(A_P+sI)^{-1}$ with integer $s>3^{2B}$. The determinant polynomial has nonnegative coefficients with sum at most $3^B$ by the arithmetic-geometric mean and $\tr A_P=2|P|-1$. Each cofactor also has nonnegative coefficients bounded in sum by $3^B$. Indeed the off-diagonal adjugate entry is the determinant on the complement of the unique path between the indices, by expanding along that path with edge entries $-1$. Its value at one is bounded by the full determinant there since $(I+A_P)^{-1}$ has norm at most one. Cross products are therefore compared without carries in base $s$.

\paragraph{Frequencies of descendant trees.}
Write $D_0$ for a fixed rooted tree on $l$ moving vertices, $N_{D_0}$ for its number of occurrences as a full descendant tree and $F_{D_0}(x)$ for the sum of $N_{D_0}(T)x^{|T|}$ over all unlabelled rooted trees. Use $T(x),\rho$ from Section~\ref{t:inverse}. Then $N_{D_0}/n$ concentrates with exponentially small tails at
\[
 p_{D_0}=\frac{\rho^l+\sum_{j\ge2} F_{D_0}(\rho^j)}
 {1+\sum_{j\ge2}\rho^j T'(\rho^j)} .
\]
Here and below the deviation is any fixed positive constant.

Indeed marking occurrences by $u$ gives
\[
 T(x,u)=x\exp\left(\sum_{j\ge1}T(x^j,u^j)/j\right)+(u-1)x^l
\]
since a copy at the root has no proper copy within it. The sum over $j\ge2$ is analytic near $(\rho,1)$ by $N_{D_0}\le n$. We have $T(\rho)=1$, since a smaller value gives analytic extension as for $U_0$ above. Put $Y=T(x,u)-(u-1)x^l$. Then
\[
 Ye^{-Y}=x\exp\left((u-1)x^l+\sum_{j\ge2}T(x^j,u^j)/j\right).
\]
For real $u$ near one the right side reaches $1/e$ at an analytic $x=\rho(u)$ near $\rho$, with positive derivative in $x$. Up to this point the small solution is analytic by inversion, first on compact subintervals below $\rho$ and then near the crossing. Nonnegative coefficients preclude a smaller radius by the Taylor argument above. Differentiation gives $-\rho'(1)/\rho=p_{D_0}$. At $u=e^s$ use any positive $x=\rho(e^s)(1-s^2)$ for small $s\ne0$. Bounding the coefficient by $T(x,e^s)x^{-n}$ and using $t_n^{1/n}\to1/\rho$ gives
\[
 \limsup n^{-1}\log\mathbb E\exp(s N_{D_0})\le p_{D_0}s+O(s^2).
\]
Both signs give the asserted tails.

We record two summations, writing $D$ for a descendant tree. First $\sum_D p_D=1$ since $\sum_D F_D=xT'$. Fix an integer $K\ge1$. Call the vertices with descendant size greater than $K$ the set $S$. For $n>K$ it is connected and contains the first mass. For $|D|>K$ let $P(D)$ consist of its root and all its child trees of size at most $K$. These are the pieces above. Then
\[
 \sum_{|D|>K} |P(D)|p_D=1.
\]
Indeed the generating function $J$ counting the sum of piece sizes over vertices is $xT'$ minus its terms through degree $K$, by the partition into pieces. Differentiating the occurrence equation at one gives $(1-T)F_D=x^{|D|}+T\sum_{j\ge2}F_D(x^j)$. Multiply by the piece sizes and sum over $|D|>K$. As $x\uparrow\rho$, the left side $(1-T)J$ tends to $1+\sum_{j\ge2}\rho^j T'(\rho^j)$ by differentiating the equation for $T$. Monotone convergence on the right gives the identity.

\paragraph{A finite optimization.}
Fix $B>K$. Use the finitely many $D$ with $K<|D|\le B$. For each possible marking of $P(D)$ including its root, list the rooted unit trees of the same size with the same marked resolvent but different unmarked rooted shape. Allow any placement of the marks matching the data. Record each possible change as the vector of differences of multiplicities of irreducible factors in the monic characteristic polynomials over the rationals, new minus old. All vectors are integral and lie in one finite coordinate space. An allowed collection of markings, with at least one for each $D$, must admit a single real linear functional strictly positive on every recorded change. Empty lists impose no constraint. Marking all vertices is always allowed.

For such a collection let $c_D$ be the least number of marks other than the root among its markings of $P(D)$. Define
\[
 L_{K,B}=\min\sum_{K<|D|\le B} p_D c_D,\qquad
 e_{K,B}=1-\sum_{K<|D|\le B}p_D(|P(D)|-1),
\]
minimizing over allowed collections. The sign test is finite rational linear feasibility by rescaling the lower bounds to one. All probabilities here can be computed to arbitrary precision. Indeed $\rho\in[1/4,1)$ is the first crossing above at $u=1$. One can first bracket it below $0.4$, since $0.4>1/e$ and the remaining terms are analytic there by the plane tree bound at the squared argument. The series at the higher powers and their derivatives have convergent geometric majorants from $t_n\le4^n$. Thus finite approximations suffice also for the minimum.

\begin{proof}[Proof of Theorem~\ref{t:densitylaw}]
Mark $S$, take cheapest markings from a minimizing collection and mark the entirety of each remaining piece. By Proposition~\ref{t:split} any simultaneous change must sum to zero in factor multiplicities. Strict positivity excludes even one shape change, so this identifies the tree. With exponentially small exceptional probability the proportion used is at most $L_{K,B}+e_{K,B}+\eta$ for any fixed $\eta>0$, by the finite occurrence estimates. To avoid any decision between close real costs, the algorithm may minimize the empirical sum using the observed counts. Postorder traversal with sizes truncated at $B+1$ identifies the finite types and their vertices in linear time for fixed cutoffs, counting word operations. If $n\le K$ simply mark all vertices.

Conversely start with an optimal marking and add $S$ for the comparison, still charging only its original marks outside $S$. Fix a small $\tau>0$. For each finite type retain those markings used at least $\tau n$ times. For small enough $\tau$ there is at least one per type with exponentially high probability, since every $p_D>0$. For the same probability bound the retained collection must be allowed. Indeed failure of strict separation puts zero in the convex hull of its change vectors. Rational elimination gives a nonempty sum of them with nonnegative integer multiplicities equal to zero. Only finitely many collections are possible, so the number of terms required is bounded by a fixed $M$.

The width of a uniform rooted unlabelled tree, the largest number of vertices at one depth, exceeds $\tau n/(M+1)$ with exponentially small probability by Panagiotou and Stufler \cite[Theorem~1.2]{PS}. Outside that event choose the indicated occurrences successively at distinct depths. Their pieces are disjoint even when their descendant trees are nested. Make all the changes. The combined characteristic polynomial and responses agree by Proposition~\ref{t:split}. Yet the unmarked rooted type changes. Every old vertex of $S$ keeps its descendant size because each piece keeps its size. If a new vertex enters $S$, its cardinality increases. Otherwise the multiset of rooted pieces at each depth of $S$ is an isomorphism invariant, and at each selected depth precisely one piece changes shape. This contradicts identification.

The discarded markings account for at most $C_{K,B}\tau n$ extra vertices in the cost comparison. Thus by decreasing $\tau$ and using the occurrence estimates, $a(T)/n\ge L_{K,B}-\eta$ except with exponentially small probability. For each $K,B$ every subsequential limit of the expectations belongs to $[L_{K,B},L_{K,B}+e_{K,B}]$. By the two summations the gap tends first to $\sum_{|D|>K}p_D$ as $B\to\infty$, then to zero as $K\to\infty$. This proves existence, exponential concentration and the claimed approximation algorithm. Positivity follows from Theorem~\ref{t:typical}. Marking the first vertex and all leaves suffices since their distance tree already has $n$ vertices. A positive density of vertices have a descendant tree of size two, so the limit is less than one.
\end{proof}

For generic positive weights with the first mass marked the limiting density has a simpler expression. In Corollary~\ref{t:minimum} let $q(D)$ be the local number selected at the root of $D$ using the rule for a nonfirst vertex. The limit is $\sum_D q(D)p_D$, again with exponential concentration. Indeed the rule sums over vertices up to a bounded root correction. It is bounded by the number of children. The sum of the latter against $p_D$ is one, by the argument for $J$ with total size $n-1$ in place of $n$. Truncate and bound the remainder by the total child count minus its truncated sum, then use the finite occurrence estimates.

\section{A question}
\begin{question}
For a uniform unlabelled planted tree, does the minimum number of sensors in Theorem~\ref{t:densitylaw}, centred by its mean and divided by $\sqrt n$, converge to a nondegenerate normal law?
\end{question}

\end{document}